%% file: main.tex
\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs}
\usepackage{hyperref}
\usepackage[backend=biber,style=numeric,sorting=nyt,giveninits=true,maxbibnames=8]{biblatex}
\hypersetup{hidelinks,pdftitle={Finite-resolution information about a common clock: alias depth, holding-time loss and the sampled Ehrenfest chain},pdfauthor={Samuil Petkov}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Pois}{Pois}
\DeclareMathOperator{\Bin}{Bin}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\NN}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\FI}{\mathcal I}

\title{Finite-resolution information about a common clock:\\alias depth, holding-time loss,\\and the sampled Ehrenfest chain}
\author{Samuil Petkov\\
Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\\
\texttt{samuil.petkov@phys.ens.psl.eu}}
\date{30 September 2026}
\begin{document}
\maketitle
\begin{abstract}
We study how much Fisher information about a common rate multiplier survives when a reaction system is observed only at discrete times. For a finite known mark law, the first loss at short sampling times is governed by an alias depth $h$, the smallest length mismatch among reaction-count fibres: the unrecovered fraction of reaction-count information is $1-F_p(\lambda)=C_p\lambda^{h-1}+O(\lambda^h)$ with an explicit alias coefficient $C_p$. For a fixed irreducible finite generator, holding times add a separate loss: the missing log-clock information is $A_2t^2+O(t^3)$, or $(A_3+H)t^3+O(t^4)$ when $A_2=0$. As a worked example we treat the stationary symmetric Ehrenfest chain of known size $\Omega$ observed at its endpoints, with sampling time $t$ and $\lambda=\Omega t$. For every population and every finite positive $t$, the exact endpoint information lies between an explicit quadratic lower bound and its matched Gaussian benchmark, $B_n\le R_n<g(t)/\lambda$, with relative width at most $1/(2\lambda)$ measured from $B_n$. The symmetric compound-Poisson benchmark is uniformly relatively accurate on $1\le\lambda\le L_\Omega$ if and only if $L_\Omega=o(\Omega)$. A formula-level comparison with the binomial AR(1) literature (Cui--Lund; Wei{\ss}--Kim) has not been completed.
\end{abstract}
\noindent\textbf{Mathematics Subject Classification (2020).} Primary 62M05; Secondary 60J27, 62B10.

\noindent\textbf{Keywords.} Fisher information; missing information; discrete-time sampling; alias depth; holding times; Ehrenfest chain; compound-Poisson approximation.

\input{sec_intro}
\input{sec_alias}

\input{sec_holding}

\input{sec_ehr_protocol}
\input{sec_cp}
\input{sec_fp_intro}

\input{finite_population_certificate}
\input{finite_gaussian_main}
\input{finite_population_residual}
\input{sec_rel}
\input{sec_scope}

\section*{AI assistance disclosure}
OpenAI GPT-5.6 Sol, accessed through ChatGPT and Codex, was used to develop
and audit the proofs and symbolic computations, and for drafting. Anthropic
Claude Opus 5.5, used through Claude Code, was used to condense and edit the
paper, verify the Gram-determinant algebra symbolically, and derive
Corollary~\ref{cor:alias-rw} and Remark~\ref{rem:birth-death}. The author
reviewed and takes responsibility for every statement and proof. AI systems
are not authors of this work, and the work has not been peer reviewed.

\printbibliography
\appendix
\input{alias_cycle_details}
\input{fixed_generator_details}
\input{population_comparison_proofs}
\input{finite_certificate_proofs}
\input{finite_residual_proof}
\input{finite_gaussian_proof}
\end{document}

%% file: sec_intro.tex
\section{Introduction}
Sampling a reaction system at discrete times does not reveal the intervening reaction counts or holding times. Both can carry information about a parameter that multiplies every transition rate. We quantify how much of the complete-trajectory Fisher information about such a common clock survives when only the sampled states are observed, and we locate the first loss exactly. The inferred clock is a fixed parameter; no distribution of random external inputs is assumed, and the physical sampling interval $\Delta$ is held fixed under differentiation. With $t=\theta\Delta$ the dimensionless sampling time, the information fraction retained is a function of $t$, or of $\lambda=\Omega t$ for a population of size $\Omega$.

\paragraph{Results.}
\emph{Reaction-count aliases} (Section~\ref{sec:alias}). For a finite known mark law with nonzero integer marks, the \emph{alias depth} $h$ is the smallest value of $\max\{|z|,|z'|\}$ over pairs of reaction-count vectors $z,z'$ of different total length with the same increment. Theorem~\ref{thm:alias} gives the loss of the compound-Poisson count experiment as $1-F_p(\lambda)=C_p\lambda^{h-1}+O_p(\lambda^h)$ with an explicit positive \emph{alias coefficient} $C_p$, and $F_p\equiv1$ when $h=\infty$. Corollary~\ref{cor:alias-rw} writes $C_p$ in terms of the $h$-step mark random walk and evaluates it for nearest-neighbour and simplex mark laws. Two mark laws with identical Gaussian moments can have different exponents (Section~\ref{sec:gaussian-counterexample}).

\emph{Holding-time loss} (Section~\ref{sec:holding}). For a fixed finite irreducible generator $Q$, Theorem~\ref{thm:classification} classifies the missing log-clock information $\mathcal M_Q(t)$ between the complete trajectory and its endpoints: $\mathcal M_Q(t)=A_2(Q)t^2+O_Q(t^3)$, and $\mathcal M_Q(t)=[A_3(Q)+H(Q)]t^3+O_Q(t^4)$ when $A_2(Q)=0$. Here $A_2,A_3$ are explicit path-alias coefficients and $H\ge0$ is the holding-time term, positive exactly when the escape rates are not all equal. Every reversible generator has $A_2>0$ (Remark~\ref{rem:birth-death}), so the $t^3$ regime requires a generator without two-cycles.

\emph{The stationary Ehrenfest chain} (Sections~\ref{sec:protocol}--\ref{sec:window}) is the worked example, observed at its full endpoint pair for a known population size $\Omega$. Theorem~\ref{thm:finite-gaussian} gives, for every $\Omega$ and finite $t>0$, the finite Gaussian envelope $B_n(t)\le R_n(\lambda)<g(t)/\lambda$ for the retained information fraction $R_n$, sharp as $\Omega\to\infty$ at fixed $t$. Theorem~\ref{thm:relative} shows that the symmetric compound-Poisson fraction $F(\lambda)$ approximates $R_\Omega(\lambda)$ uniformly in relative error on $1\le\lambda\le L_\Omega$ if and only if $L_\Omega=o(\Omega)$.

\paragraph{Scope.}
All statements concern Fisher information, not the efficiency of a particular estimator. The alias and holding-time expansions hold for known finite mark laws, finite constant-escape chains and fixed finite irreducible generators; their remainders are not uniform over increasing populations or disappearing edges. For the Ehrenfest chain, the Gaussian envelope bounds the exact endpoint information at every population and positive sampling time, whereas the sharp window concerns the compound-Poisson fraction. Approximation accuracy does not mean that the retained fraction of trajectory information is close to one. The constants in Theorems~\ref{thm:uniform} and \ref{thm:relative} are universal but not optimized, and the Gaussian envelope is proved for the stationary symmetric Ehrenfest experiment only.

\paragraph{Status of the comparison with binomial autoregression.}
A formula-level comparison of the Ehrenfest results below with Cui and Lund \cite{CuiLund2010} and Wei{\ss} and Kim \cite{WeissKim2013,WeissKimMoments2013} (binomial AR(1)) has not been completed. The paired aggregate counts of the Ehrenfest chain belong to the classical bivariate-binomial and binomial-autoregressive families, so parts of the Ehrenfest results may already follow from moment calculations in that literature; we have not checked which. No priority over those articles is claimed for the Ehrenfest results.

\paragraph{Relation to previous work.}
Duval and Hoffmann \cite[Definition~1 and Theorems~1--3]{DuvalHoffmann2011} studied intensity inference for the same limiting compound-Poisson process with symmetric Bernoulli marks in microscopic, intermediate and macroscopic sampling regimes. Their published increment law and score \cite[Eqs.~(18) and (22)--(23)]{DuvalHoffmann2011} give the benchmark $F$ used here. Their estimator comparison \cite[Theorems~4--5]{DuvalHoffmann2011} is relative to the sampled-data experiment, not to a continuously observed jump trajectory. Further coarse-scale limitations for compound-Poisson inference appear in \cite{Duval2014}; high-frequency nonparametric estimation of jump laws \cite{ComteGenonCatalot2010} and high-frequency Fisher-information asymptotics for L\'evy models \cite{AitSahaliaJacod2008} address different experiments.

Likelihood computation for discretely observed finite-state chains is established \cite{KalbfleischLawless1985,BladtSorensen2005}; Kalbfleisch and Lawless obtain the score and expected information of panel-observed chains from derivatives of the transition matrix. For one-parameter birth or death processes, the choice of observation times and the comparison of discrete with continuous sampling have been treated as optimal-design problems \cite{BeckerKersting1983,PagendamPollett2010}, and A{\"i}t-Sahalia and Mykland \cite{AitSahaliaMykland2003} compare the losses caused by discrete and by random sampling of diffusions. We have not compared their small-interval behaviour with Theorem~\ref{thm:classification}. Our use of the word alias refers to unequal-length reaction-count fibres. It is distinct from the aliasing and identification problem for continuous-time models observed at discrete times \cite{Phillips1973}, and from the embedding problem of whether, and how uniquely, a transition matrix is the exponential of a generator \cite{Kingman1962,IsraelRosenthalWei2001}. Here the generator is known up to the common clock, and the question is how much Fisher information about that clock the sampled states retain. The conditional-score identity used below is the missing-information principle \cite{Louis1982,Pollard2013}. Endpoint-conditioned jump counts, occupation-time moments, and their use in observed information are established for parameterized finite chains \cite{HobolthJensen2005,HobolthJensen2011,TataruHobolth2011}. For reaction networks, see pathwise information \cite{Pantazis2013} and experimental design \cite{Komorowski2011,FoxMunsky2019}. Transition-score additivity and Gaussian Fisher-information calculations are established ingredients for correlated processes \cite{Radaelli2023}; the standard Gaussian mean-and-covariance formula \cite[Section~3.1]{Radaelli2023} supplies our Gaussian benchmark. Diaconis and Griffiths \cite[Theorem~1 and Section~6]{DiaconisGriffiths2012} characterize correlated Bernoulli pair representations and the associated Ehrenfest transition kernels, including their normal and Poisson process limits; the stationary endpoint representation used here is a classical special case. The quadratic lower projection uses classical score-projection principles and fourth moments.

Moor et al.~\cite{Moor2026} already demonstrate Gaussian reaction-versus-state information discrepancies and their connection to multistate sensing. Kinetic and clock uncertainty relations \cite{DiTerlizziBaiesi2019,Prech2025,Macieszczak2024} identify dynamical activity, timing information, and sufficient count statistics. Integer fibres and moves are standard in algebraic statistics \cite{DiaconisSturmfels1998}, and exact cancellation of lattice jumps and its effect on compound-Poisson intensity estimation are explicit in Coca \cite[Section 2.3.1, Eq. (2.17), and Lemma 2.2]{Coca2018}, whose jump law is unknown. Here the finite mark law is known, and we identify the first unequal-length fibre and its parametric Fisher-information loss coefficient.

%% file: sec_alias.tex
\section{Reaction-count aliases determine the first loss term}\label{sec:alias}
Let $\nu_1,\ldots,\nu_r\in\mathbb Z^d\setminus\{0\}$ be a finite mark set,
with $p_i>0$, $\sum_i p_i=1$. Repeated marks are allowed. Write $S$ for the
matrix with these columns and let
\begin{equation}\label{eq:frozen}
 Z_i\stackrel{\rm ind}{\sim}\Pois(\lambda p_i),\quad
 K=\sum_i Z_i,\quad D=SZ,\quad
 F_p(\lambda)=1-\lambda^{-1}\E\Var(K\mid D).
\end{equation}
This is the frozen-intensity experiment; it is not automatically the exact
one-bin experiment of a state-dependent network.

\begin{definition}[Unequal-length alias depth]
For $d\in\mathbb Z^d$ and $k\ge0$ put
\begin{equation}\label{eq:bk}
 b_{d,k}=\sum_{\substack{z\in\NN^r:\,Sz=d,\,|z|=k}}
                 \prod_{i=1}^r\frac{p_i^{z_i}}{z_i!}.
\end{equation}
If the fibre over $d$ supports at least two distinct lengths, denote its
smallest and next smallest lengths by $m_d$ and $k_d$. Let
$h=\min_d k_d$, or $h=\infty$ if no such fibre exists.
\end{definition}
Equivalently, $h$ is the smallest value of
$\max\{|z|,|z'|\}$ for $Sz=Sz'$ and $|z|\ne|z'|$.
$\NN$ denotes the nonnegative integers. Same-length aliases do not hide the total reaction count and hence do not
lose information about its common intensity.

\begin{theorem}[Alias-depth expansion]\label{thm:alias}
Let $F_p$ be the retained fraction of the frozen experiment
\eqref{eq:frozen}, and let $h$, $b_{d,k}$, $m_d$, $k_d$ be as in the
preceding definition. If $h<\infty$, then $h\ge2$ and
\begin{equation}\label{eq:alias}
 1-F_p(\lambda)=C_p\lambda^{h-1}+O_p(\lambda^h),
 \qquad
 C_p=\sum_{d:\,k_d=h}(h-m_d)^2b_{d,h}>0.
\end{equation}
If $h=\infty$, then $F_p(\lambda)=1$ for every $\lambda>0$.
\end{theorem}

The proof of Theorem~\ref{thm:alias} is in Appendix~\ref{app:alias-details}.

The coefficient has a random-walk form. Let $\xi_1,\xi_2,\ldots$ be
independent with $\PP(\xi_\ell=\nu)=\sum_{i:\,\nu_i=\nu}p_i$, put
$\zeta_k=\xi_1+\cdots+\xi_k$ ($\zeta_0=0$), and let
$\mathcal Z_k=\{d:\PP(\zeta_k=d)>0\}$.

\begin{corollary}[Random-walk form of the alias coefficient]\label{cor:alias-rw}
If $h<\infty$, then
\begin{equation}\label{eq:alias-rw}
 C_p=\frac1{h!}\sum_{m=0}^{h-1}(h-m)^2\,\PP(\zeta_h\in\mathcal Z_m).
\end{equation}
For every finite nonzero mark law,
$1-F_p(\lambda)=\bigl[2\PP(\zeta_2=0)+\tfrac12\PP(\zeta_2\in\mathcal Z_1)\bigr]\lambda
+O_p(\lambda^2)$, and the bracket vanishes exactly when $h\ge3$.
In particular:
\begin{enumerate}
\item for nearest-neighbour marks $\pm e_j$ in $\mathbb Z^d$ with
 probabilities $p_j^\pm\ge0$ (marks of probability zero omitted), one has $h=2$ if some $p_j^+p_j^->0$, and then
 $C_p=4\sum_jp_j^+p_j^-$; otherwise $h=\infty$;
\item for the simplex marks $e_1,\ldots,e_d,-(e_1+\cdots+e_d)$ in
 $\mathbb Z^d$, $d\ge1$, with probabilities $p_1,\ldots,p_d,p_0>0$,
 one has $h=d+1$ and $C_p=(d+1)^2\prod_{i=0}^dp_i$.
\end{enumerate}
\end{corollary}
\begin{proof}
By the multinomial theorem, $b_{d,k}=\PP(\zeta_k=d)/k!$. For $m<h$, the
sets $\mathcal Z_m$ are pairwise disjoint, since a common point would be an
unequal-length alias of maximal length below $h$. If $d\in\mathcal Z_m\cap
\mathcal Z_h$ with $m<h$, the same argument shows that $m$ is the smallest
length of the fibre over $d$ and that no length lies strictly between $m$
and $h$; hence $m_d=m$ and $k_d=h$. Conversely, $k_d=h$ means
$d\in\mathcal Z_{m_d}\cap\mathcal Z_h$. Summing over $m$ gives
\eqref{eq:alias-rw}. If $h=2$, only $m=0,1$ occur, giving the bracket.
If $h\ge3$, both probabilities in the bracket are zero, because a positive
one would be an alias of lengths $0,2$ or $1,2$, and
Theorem~\ref{thm:alias} gives $1-F_p=O_p(\lambda^2)$; the case $h=\infty$ is
trivial.
For nearest-neighbour marks, every coordinate sum of $\zeta_2$ is even and
of $\zeta_1$ odd, so $\PP(\zeta_2\in\mathcal Z_1)=0$ and
$\PP(\zeta_2=0)=2\sum_jp_j^+p_j^-$. If no opposite pair is present, the
increment determines every count. For the simplex marks, the integer kernel
of the mark matrix is spanned by $(1,\ldots,1)$, so distinct-length aliases
differ by a positive multiple of that vector. The smallest maximal length is
$d+1$, attained only by the return to zero from the empty word, with
$\PP(\zeta_{d+1}=0)=(d+1)!\prod_ip_i$.
\end{proof}
For the two laws of Section~\ref{sec:gaussian-counterexample} below,
\eqref{eq:alias-rw} reproduces $C_A=9\cdot\frac16\cdot\frac29=\frac13$ and
$C_B=\frac12\bigl(4\cdot\frac16+\frac13\bigr)=\frac12$.

\begin{remark}[A graph version]
The same proof applies to every finite, constant-escape-rate chain
$q_\theta=\theta a(P-I)$ with $P_{ii}=0$, started in a positive stationary law.
Replace $b_{d,k}$ by $\pi_i(P^k)_{ij}/k!$ and observe $(i,j)$.
The alias depth is then the first pair of different-length directed walks
with the same starting and ending states. Artificial self-transitions from
uniformization must not be counted as observed reactions.
\end{remark}

\subsection{Identical Gaussian moments do not fix the exponent}\label{sec:gaussian-counterexample}
Consider the two frozen mark laws
\begin{align*}
 A &: (1,0),\ (0,1),\ (-1,-1), &&p=1/3,\\
 B &: \pm(1,0),\ \pm(0,1),\ \pm(-1,-1), &&p=1/6.
\end{align*}
Both have zero mean and second-moment matrix
$C=\frac13\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$.
Their Gaussian increment experiments are therefore identical:
$D_G\sim N(0,\lambda C)$. In law $A$, the first unequal-length alias is the
three-jump return to zero; $b_{0,3}=1/27$. For law $B$, the two-jump return
has $b_{0,2}=1/12$ and each of its six marks also has a two-jump
representation with $b_{d,2}=1/36$. Theorem~\ref{thm:alias} yields
\begin{equation}\label{eq:GaussianCounterexample}
 1-F_A(\lambda)=\tfrac13\lambda^2+O(\lambda^3),\qquad
 1-F_B(\lambda)=\tfrac12\lambda+O(\lambda^2).
\end{equation}
This is a counterexample at the fixed-intensity level, not a claim that two
complete state-dependent networks have the same drift Jacobian.

%% file: sec_holding.tex
\section{Holding-time information loss}\label{sec:holding}
Constant escape is essential to replacing the complete score by a jump
count. Let $Q$ be an irreducible finite-state row generator on at least two
states, with off-diagonal
rates $q_{ij}$, escape rates $a_i=\sum_{j\ne i}q_{ij}$ and stationary law
$\pi$. Take $X_0\sim\pi$; this initial law is independent of the common
clock parameter. The unknown parameter multiplies $Q$. In dimensionless time
$t=\theta\Delta$, the complete log-$\theta$ score is
\begin{equation}\label{eq:holdingscore}
 S_t=K_t-\int_0^t a(X_u)\,du,
 \qquad \E S_t^2=\bar a t,\quad \bar a=\sum_i\pi_i a_i.
\end{equation}
The endpoint-conditioned count and dwelling-time machinery, including
the observed-score and missing-information identities, is established
\cite{HobolthJensen2005,HobolthJensen2011}; the following coefficient makes
the holding-time contribution to information loss explicit.

\begin{proposition}[Irreducible holding-time loss]\label{prop:holding}
Let $\mathcal H$ contain the initial state and the ordered visited-state
sequence, but not the jump times. As $t\downarrow0$,
\begin{equation}\label{eq:holdinglower}
 \E\Var(S_t\mid\mathcal H)
 =\frac{t^3}{12}\sum_{i,j\ne i}\pi_iq_{ij}(a_i-a_j)^2+O_Q(t^4).
\end{equation}
The missing information when only the endpoints are observed is at least
this quantity.
\end{proposition}
\begin{proof}
For exactly one jump $i\to j$, its time $U$ has conditional density
proportional to $e^{-a_i u-a_j(t-u)}$ on $[0,t]$. Rescaling by $t$ and
expanding the bounded exponential shows
$\Var(U\mid\mathcal H)=t^2/12+O_Q(t^3)$. On this event,
$S_t=1-a_jt-(a_i-a_j)U$, and the event probability is
$\pi_iq_{ij}t+O_Q(t^2)$. Summation gives the displayed leading term.
For no jumps there is no conditional variance. On a skeleton with at least
two jumps, the integral in \eqref{eq:holdingscore} lies in an interval of
length at most $a_{\max}t$, whereas $K_t$ is fixed by the skeleton. Such
skeletons have total probability $O_Q(t^2)$ by Poisson domination, giving
an $O_Q(t^4)$ contribution. Finally, the endpoint observation is a function
of $\mathcal H$, so conditional variance decomposition proves the lower
bound.
\end{proof}

\subsection{A local classification for every finite irreducible chain}
The holding-time term can be combined with path aliases to classify the
first loss order for every finite irreducible chain. Write $B$ for the off-diagonal part of $Q$,
so that $B_{ii}=0$, and let $m_{ij}$ be the shortest directed-walk length
from $i$ to $j$, with $m_{ii}=0$. Define the graph alias depth $h$ as the
smallest second distinct walk length among all ordered endpoint pairs.
Irreducibility ensures $h<\infty$. Put
\begin{align}
 A_2(Q)&=\frac12\sum_i\pi_i\left[
     4(B^2)_{ii}+\sum_{j\ne i:\,q_{ij}>0}(B^2)_{ij}\right],
       \label{eq:A2}\\
 H(Q)&=\frac1{12}\sum_{i,j\ne i}\pi_iq_{ij}(a_i-a_j)^2.
       \label{eq:Hgeneral}
\end{align}
When $A_2(Q)=0$, also define
\begin{equation}\label{eq:A3}
 A_3(Q)=\frac16\sum_{i,j:\,m_{ij}<3}
                  \pi_i(3-m_{ij})^2(B^3)_{ij}.
\end{equation}

\begin{theorem}[Endpoint information at small times]\label{thm:classification}
For a fixed finite irreducible $Q$ on at least two states, let
\begin{equation}\label{eq:generalM}
 \mathcal M_Q(t)=\bar a t-
 t^2\sum_{i,j}\pi_i\frac{((Qe^{tQ})_{ij})^2}{(e^{tQ})_{ij}}.
\end{equation}
This is the missing log-clock information between the full trajectory and
its endpoints. With $A_2$, $H$, $A_3$ from
\eqref{eq:A2}--\eqref{eq:A3} and the graph alias depth $h$ defined above,
as $t\downarrow0$,
\begin{equation}\label{eq:Mtwo}
 \mathcal M_Q(t)=A_2(Q)t^2+O_Q(t^3).
\end{equation}
If $A_2(Q)=0$, then
\begin{equation}\label{eq:Mthree}
 \mathcal M_Q(t)=[A_3(Q)+H(Q)]t^3+O_Q(t^4).
\end{equation}
Consequently, if escape rates are not constant, the fractional information
loss has power $\min\{h-1,2\}$. If they are constant, its power is $h-1$
with the coefficient given by the graph form of Theorem~\ref{thm:alias}.
All remainders concern a fixed generator, not a family with vanishing edges
or increasing state space.
\end{theorem}

The proof of Theorem~\ref{thm:classification} is in
Appendix~\ref{app:fixed-generator-details}.

For a heterogeneous three-cycle with rates $(1,2,3)$, for example,
$\bar a=18/11$, $A_2=0$, $A_3=9$, and $H=3/11$. Hence
$\mathcal M_Q(t)=(102/11)t^3+O(t^4)$: count and holding-time effects enter
at the same order and add. For the Ehrenfest
chain with $\Omega$ particles, the same formula gives $A_2=\Omega(\Omega+1)$ and $H=0$. Dividing by the full
information $\Omega t$, the leading loss of the retained fraction is
$(1+1/\Omega)\lambda$ with $\lambda=\Omega t$.

\begin{remark}[Reversible and birth--death generators]\label{rem:birth-death}
If $Q$ is reversible, every allowed edge $i\to j$ has $q_{ji}=\pi_iq_{ij}/\pi_j>0$,
so $(B^2)_{ii}\ge q_{ij}q_{ji}>0$ and $A_2(Q)>0$. The endpoint loss of a
reversible generator is therefore always of order $t^2$; the $t^3$ regime
of \eqref{eq:Mthree}, where $H$ enters, requires a generator without
two-cycles. For a birth--death chain with birth rates $\beta_i$, death
rates $\delta_i$ (absent rates set to zero) and $a_i=\beta_i+\delta_i$,
there are no two-step shortcuts, and detailed balance
$\pi_i\beta_i=\pi_{i+1}\delta_{i+1}$ gives
\[
 A_2(Q)=2\sum_i\pi_i(\beta_i\delta_{i+1}+\delta_i\beta_{i-1}),\qquad
 H(Q)=\frac16\sum_i\pi_i\beta_i(a_{i+1}-a_i)^2 .
\]
Here $H$ is the explicit holding-time lower bound of
Proposition~\ref{prop:holding}, not a leading-order term. For the Ehrenfest
chain, $a_i\equiv\Omega$ gives $H=0$ and $A_2=\Omega(\Omega+1)$, as above.
\end{remark}

%% file: sec_ehr_protocol.tex
\section{Worked example: observation protocol and exact information for the Ehrenfest chain}\label{sec:protocol}
Fix $T>0$, $\theta\in[\theta_-,\theta_+]\subset(0,\infty)$, and an integer
$\Omega\ge1$. Let $N$ be the stationary chain on $\{0,\ldots,\Omega\}$ with
\begin{equation}\label{eq:rates}
 q_\theta(n,n+1)=\theta(\Omega-n),\qquad
 q_\theta(n,n-1)=\theta n.
\end{equation}
The stationary law $\pi_\Omega(n)=2^{-\Omega}\binom\Omega n$ is independent of
$\theta$. We observe exact instantaneous counts at $0,\Delta,\ldots,M\Delta$,
where
\begin{equation}\label{eq:scales}
 M=\lfloor T/\Delta\rfloor,\quad \tau=M\Delta,\quad
 t=\theta\Delta,\quad \lambda=\Omega\theta\Delta.
\end{equation}
Every parameter derivative holds $(\Omega,\Delta,T)$ fixed. In particular,
$\lambda$ labels an asymptotic regime and is not a parameter-dependent design.

\subsection{Finite-sum likelihood}
Each of the $\Omega$ independent particles flips between two states at rate
$\theta$. Set $p=(1-e^{-2t})/2$. Conditional on $N_0=n$, the increment is
$U-V$, where $U\sim\Bin(\Omega-n,p)$ and $V\sim\Bin(n,p)$ independently.
Writing $d=m-n$ gives
\begin{equation}\label{eq:transition}
 P_t(n,m)=\sum_v\binom{\Omega-n}{v+d}\binom nv
       p^{2v+d}(1-p)^{\Omega-2v-d},
\end{equation}
with the sum restricted to valid binomial indices.

\begin{proposition}[Exact sampled information]\label{prop:exact}
The information about $\theta$ in the sampled counts is
\begin{equation}\label{eq:exactFI}
 \FI_{\Omega,\Delta,T}(\theta)
 =M\Delta^2\sum_{n,m=0}^{\Omega}\pi_\Omega(n)
       \frac{(\partial_t P_t(n,m))^2}{P_t(n,m)}.
\end{equation}
If $K$ is the actual number of jumps in one interval, define
\begin{equation}\label{eq:R}
 R_\Omega(\lambda)=\frac{\Var(\E[K\mid N_0,N_\Delta])}{\lambda}.
\end{equation}
Then
\begin{equation}\label{eq:missing}
 R_\Omega(\lambda)=1-\frac{\E\Var(K\mid N_0,N_\Delta)}{\lambda},
 \qquad
 \frac{\FI_{\Omega,\Delta,T}(\theta)}{\Omega T/\theta}
 =\frac{\tau}{T}R_\Omega(\lambda).
\end{equation}
\end{proposition}
\begin{proof}
The log likelihood is a sum of transition log likelihoods; its initial term
has zero score. Each transition score has conditional mean zero given the
past. Cross terms therefore vanish, giving \eqref{eq:exactFI} by stationarity.
The total escape rate is $\Omega\theta$, independently of the state, so
$K\sim\Pois(\lambda)$ independently of $N_0$. Conditional on $K$, the embedded
chain and jump times have no further dependence on $\theta$. The complete
score is $(K-\lambda)/\theta$. Differentiation under the finite-state
Poisson mixture gives the observed score
$\E[K-\lambda\mid N_0,N_\Delta]/\theta$. Conditional variance decomposition
proves \eqref{eq:missing}. Over $[0,T]$ the full score has variance
$\Omega T/\theta$.
\end{proof}
The transition-score additivity used here is the stationary first-order
case of the Markov formula in
\cite[Eqs.~(30) and (34)]{Radaelli2023}, with zero initial-law information.
It follows from conditional zero scores, not from
independence of successive observations.
The observed score is the conditional expectation of the complete score,
an instance of the missing-information principle
\cite{Louis1982,Pollard2013}; here direct differentiation establishes
the identity for this finite-state Poisson mixture.

%% file: sec_cp.tex
\section{The compound-Poisson benchmark}
Let $U,V$ be independent $\Pois(\lambda/2)$ variables, and put
$K=U+V$, $D=U-V$. Define
\begin{equation}\label{eq:F}
 F(\lambda)=\frac{\Var(\E[K\mid D])}{\lambda}
 =\lambda\sum_{d\in\mathbb Z}\frac{(p_\lambda'(d))^2}{p_\lambda(d)},
 \qquad p_\lambda(d)=e^{-\lambda}I_{|d|}(\lambda).
\end{equation}
This is the symmetric compound-Poisson intensity experiment of
\cite[Eqs.~(18), (22)--(23) and (29)]{DuvalHoffmann2011}, normalized by
complete-jump information. We record elementary estimates needed for the
finite-population reduction, independently of a Gaussian limit theorem.

\begin{lemma}\label{lem:Fbounds}
For every $\lambda>0$,
\begin{equation}\label{eq:Fbounds}
 0<F(\lambda)<1,\qquad
 \frac1{1+2\lambda}\le F(\lambda)\le\min\{1,2/\lambda\}.
\end{equation}
Moreover $F$ is continuous on $(0,\infty)$, $F(\lambda)\to1$ as
$\lambda\downarrow0$, and $F(\lambda)\to0$ as $\lambda\to\infty$.
\end{lemma}

The proof of Lemma~\ref{lem:Fbounds} is in Appendix~\ref{app:population-proofs}.

\subsection{Uniform additive and relative comparisons}
\begin{theorem}[Uniform additive crossover]\label{thm:uniform}
Let $R_\Omega$ be the retained fraction \eqref{eq:R} of the stationary
Ehrenfest experiment and $F$ the compound-Poisson fraction \eqref{eq:F}.
There is a universal constant $C$ such that, for every integer $\Omega\ge1$,
\begin{equation}\label{eq:uniform}
 \sup_{\lambda>0}|R_\Omega(\lambda)-F(\lambda)|
 \le C\Omega^{-1/4}\sqrt{\log(e\Omega)}.
\end{equation}
Consequently, uniformly for $0<\Delta\le T$ and
$\theta\in[\theta_-,\theta_+]$,
\begin{equation}\label{eq:uniformhorizon}
 \left|\frac{\FI_{\Omega,\Delta,T}(\theta)}{\Omega T/\theta}
       -F(\Omega\theta\Delta)\right|
 \le C\Omega^{-1/4}\sqrt{\log(e\Omega)}+
       \frac2{\Omega\theta_-T}.
\end{equation}
\end{theorem}

The clipped-score and tail estimates, and the complete proof of
Theorem~\ref{thm:uniform}, are given in Appendix~\ref{app:population-proofs}.

Theorem~\ref{thm:uniform} gives additive error even when the information
fraction vanishes. The relative approximation in Section~\ref{sec:window} identifies its exact
window of validity. At finite
population, the fraction is not a function independent of $\Omega$: for
example,
\begin{equation}\label{eq:omegaone}
 R_1(\lambda)=\frac{4\lambda}{e^{4\lambda}-1}\ne F(\lambda).
\end{equation}

%% file: sec_fp_intro.tex
\section{A finite Gaussian envelope for the Ehrenfest chain}
\label{sec:finite-certificate}
Write $n=\Omega$, $t=\theta\Delta$ and $\lambda=nt$. Take the exact
endpoint pair $Y=(N_0,N_\Delta)$, actual reaction count $K$, and
endpoint log-clock score $S=\E[K-\lambda\mid Y]$. Thus
$\E S^2=\lambda R_n(\lambda)$. For the quadratic certificates, define
\[
 A=N_0+N_\Delta-n,\quad D=N_\Delta-N_0,\quad
 p=(1-e^{-2t})/2,\quad u=n(1-p),\quad q=np,
\]
and $W_1=A^2-u$, $W_2=D^2-q$. Let $\Pi_2$ be orthogonal projection in
endpoint $L^2$ onto $\operatorname{span}\{W_1,W_2\}$.
The centering constants are evaluated at the parameter of interest and
held fixed when differentiating score moments. The complete projection
calculation is in Appendix~\ref{app:finite-proofs}.
Define also the explicit scalar reference
\begin{equation}\label{eq:g}
 g(t)=4t^2\frac{e^{-4t}(1+e^{-4t})}{(1-e^{-4t})^2}
      =\tfrac12-t+O(t^2).
\end{equation}

%% file: finite_population_certificate.tex
\subsection{All-population information bounds}
The following bounds hold at every population size. They use the classical
conditional-score principle and a model-specific quadratic projection,
together with the prediction-risk form of missing information.

Define
\begin{align}
 H_0(t)&=\frac{4t}{e^{4t}-1},&
 B_n(t)&=\frac{4t(e^{4t}+1)}
 {(e^{4t}-1)\{n(e^{4t}-1)+2\}},\label{eq:finite-endpoint-bounds}\\
 c_n&=1+\frac1n,&
 \ell_n(\lambda)&=\frac{c_n\lambda e^{-\lambda}}{1+\lambda^2/2},\notag\\
 U_n(\lambda)&=1+\lambda-
       \left[1+\left(1-\frac1n\right)\lambda\right]e^{-\lambda}.
       &&\label{eq:finite-loss-bounds}
\end{align}
Both $H_0$ and $B_n$ have continuous value one at zero, while $\ell_n(0)$
and $U_n(0)$ are zero. Whenever a zero-time information fraction is used,
it means the limit $R_n(0)=1$, not the quotient in \eqref{eq:R} at zero.

\begin{theorem}[All-population information bounds]\label{thm:finite-certificate}
In the stationary experiment of Proposition~\ref{prop:exact}, for every
integer $n\ge1$ and $t>0$,
\begin{equation}\label{eq:finite-certificate}
 \max\{B_n(t),1-U_n(nt)\}\le R_n(nt)
 \le\min\{H_0(t),1-\ell_n(nt)\}.
\end{equation}
In particular,
\begin{equation}\label{eq:finite-loss-certificate}
 \ell_n(\lambda)\le1-R_n(\lambda)\le U_n(\lambda),
 \qquad\lambda>0.
\end{equation}
For $n=1$, the labelled and aggregate endpoint experiments coincide, and
$R_1(t)=B_1(t)=H_0(t)$.
\end{theorem}

The proof of Theorem~\ref{thm:finite-certificate} is in
Appendix~\ref{app:finite-proofs}.

\paragraph{Relation to the sharp window.}
The quadratic lower bound has a direct connection to the matched Gaussian
information $g(t)$ in \eqref{eq:g}:
\begin{equation}\label{eq:finite-gaussian-identity}
 nt B_n(t)=g(t)\frac{n(e^{4t}-1)}{n(e^{4t}-1)+2}.
\end{equation}
It has the correct leading information when $\lambda\to\infty$ and
$\lambda=o(n)$, since $\lambda B_n(\lambda/n)\to1/2$, and at fixed
$0<t\le(\log2)/2$, where $ntB_n(t)\to g(t)$ and
the finite residual certificate below gives $ntR_n(nt)\to g(t)$. In contrast, at
fixed $\lambda>0$, $B_n(\lambda/n)\to1/(1+2\lambda)$; the lower bound
does not recover the whole function $F(\lambda)$.
For $n\ge2$, the quadratic projection defined above satisfies
\begin{equation}\label{eq:finite-projection-residual}
 \lambda\{R_n(\lambda)-B_n(\lambda/n)\}
       =\E[(S-\Pi_2S)^2].
\end{equation}
Section~\ref{sec:finite-residual} gives an explicit upper certificate for this residual.
It encloses information relative to the quadratic reference $B_n$.
Together with the clipped-score coupling, it also proves the sharp relative
comparison with $F$ in Section~\ref{sec:window}.

%% file: finite_gaussian_main.tex
\subsection{A finite Gaussian envelope}
The matched Gaussian pair has means $(n/2,n/2)$, marginal variances $n/4$,
and correlation $\rho=e^{-2t}$, as do the exact counts. Its log-clock
information is $g(t)$ from \eqref{eq:g}. The proof uses the
posterior parity recurrence to construct three
latent polynomials with zero conditional mean; their Gram matrix bounds
the conditional second Krawtchouk score. It includes every endpoint cell
and uses no Gaussian approximation.

\begin{theorem}[A finite Gaussian information envelope]
\label{thm:finite-gaussian}
In the stationary Ehrenfest experiment of Proposition~\ref{prop:exact},
let $R_n$ be the retained information fraction \eqref{eq:R}, $B_n$ the
quadratic reference \eqref{eq:finite-endpoint-bounds} and $g$ the matched
Gaussian information \eqref{eq:g}. For every integer $n\ge1$ and finite
$t>0$, with $\lambda=nt$,
\begin{equation}\label{eq:finite-gaussian-envelope}
 B_n(t)\le R_n(\lambda)<\frac{g(t)}{\lambda}.
\end{equation}
In particular,
\begin{equation}\label{eq:finite-gaussian-relative}
 1\le\frac{R_n(\lambda)}{B_n(t)}
 <1+\frac{2}{n(e^{4t}-1)}
 \le1+\frac{1}{2\lambda}.
\end{equation}
Thus $\lambda\ge5$ suffices for a relative interval of width at most
ten percent around $B_n$, at every population size and sampling time.
For each fixed $t>0$, the envelope is asymptotically sharp:
\begin{equation}\label{eq:finite-gaussian-limit}
 ntR_n(nt)\longrightarrow g(t),\qquad n\longrightarrow\infty.
\end{equation}
\end{theorem}

The complete proof, including the singular populations $n=1,2,3$ and an
explicit strict correction for $n\ge4$, is in
Appendix~\ref{app:finite-gaussian}.

%% file: finite_population_residual.tex
\subsection{An explicit certificate for the endpoint-score residual}
\label{sec:finite-residual}
The quadratic bound $B_n$ can also be supplied with a finite upper
companion. The certificate concerns the exact stationary endpoint
experiment. It identifies the residual with a conditional binomial score,
then bounds that score by a polynomial with an exactly computable second
moment. The conditional-score principle is classical
\cite{Louis1982}, as is the Krawtchouk--Ehrenfest framework
\cite{DiaconisGriffiths2012}; the required normalization and identities
are derived here.

With the endpoint pair $Y$, the statistics $A,D$, the endpoint log-clock
score $S$, the centered quadratics $W_1,W_2$ and the projection $\Pi_2$ of
Section~\ref{sec:finite-certificate}, define the endpoint-score residual
\begin{equation}\label{eq:residual-E}
 E_n(t)=\E[(S-\Pi_2S)^2]
       =\lambda\{R_n(\lambda)-B_n(t)\},\qquad\lambda=nt.
\end{equation}
For the following formulas, put
\begin{align}
 s&=1-p,&r&=1-2p=e^{-2t},\notag\\
 w&=ps,&\nu&=nw,\notag\\
 h&=p^2+s^2=1-2w,&
 \gamma&=\frac{tr}{w}=\frac{2t}{\sinh(2t)},\notag\\
 d&=2\nu+r^2,&e&=2\nu+3-14w,
 \label{eq:residual-parameters}
\end{align}
where $p=(1-e^{-2t})/2$. Define the polynomial
\begin{equation}\label{eq:residual-V}
 \mathcal V_n(p)=2n(n-1)w^2
 \left[h^2+4hr^2+(n-2)wh+(11n-14)wr^2\right]
\end{equation}
and the explicit certificate
\begin{equation}\label{eq:residual-T}
 T_n(t)=\frac{\gamma^2r^2\mathcal V_n(p)}{d^2e^2}.
\end{equation}

\begin{theorem}[Finite residual and relative information bounds]
\label{thm:finite-residual}
Let $R_n$, $B_n$, $E_n$ and $T_n$ be as in \eqref{eq:R},
\eqref{eq:finite-endpoint-bounds}, \eqref{eq:residual-E} and
\eqref{eq:residual-T}, with $\lambda=nt$.
For every integer $n\ge2$ and $0<t\le a_0=(\log2)/2$,
\begin{equation}\label{eq:residual-uniform}
 0\le E_n(t)\le T_n(t)
 \le\frac{3}{2\lambda}+\frac{5}{8\lambda^2}.
\end{equation}
Consequently,
\begin{align}
 B_n(t)&\le R_n(\lambda)
 \le B_n(t)+\frac{3}{2\lambda^2}+\frac{5}{8\lambda^3},
 \label{eq:residual-additive}\\
 B_n(t)&\le R_n(\lambda)
 \le B_n(t)\left(1+\frac3\lambda+\frac2{\lambda^2}\right).
 \label{eq:residual-relative}
\end{align}
Only when $\lambda\ge1$ may the upper terms be simplified to
$E_n(t)\le17/(8\lambda)$ and
$R_n(\lambda)\le B_n(t)+17/(8\lambda^2)$.
The sharper relative interval width supplied by $T_n$ is
\begin{equation}\label{eq:residual-relative-sharp}
 \frac{T_n(t)}{\lambda B_n(t)}
 =\frac{r^2\mathcal V_n(p)}{d e^2\nu h}.
\end{equation}
\end{theorem}

For $n=1$, Theorem~\ref{thm:finite-certificate} gives $R_1=B_1$ exactly.
The complete conditional-polynomial and global moment proof is in
Appendix~\ref{app:finite-proofs}.

%% file: sec_rel.tex
\section{Relative agreement and the sharp sampling window}\label{sec:window}
The stationary particle representation permits control of the observed score
at intensities where additive convergence does not determine relative error.

\begin{theorem}[Relative crossover and sharp window]\label{thm:relative}
Let $R_\Omega$ and $F$ be as in \eqref{eq:R} and \eqref{eq:F}, and
put $t_0=(\log2)/2$. For every integer $\Omega\ge16$ and real
$1\le L\le t_0\Omega$,
\begin{equation}\label{eq:relativewindow}
 \sup_{1\le\lambda\le L}
 \left|\frac{R_\Omega(\lambda)}{F(\lambda)}-1\right|
 \le\frac{9L}{\Omega}
       +2000\Omega^{-1/6}\log(e\Omega)^{1/3}.
\end{equation}
For every deterministic sequence $L_\Omega\ge1$,
\begin{equation}\label{eq:relativeiff}
 \sup_{1\le\lambda\le L_\Omega}
 \left|\frac{R_\Omega(\lambda)}{F(\lambda)}-1\right|\longrightarrow0
 \quad\Longleftrightarrow\quad
 L_\Omega/\Omega\longrightarrow0.
\end{equation}
More precisely, for fixed $0<t\le t_0$, writing
$p=(1-e^{-2t})/2$,
\begin{equation}\label{eq:relativeboundary}
 \frac{R_\Omega(\Omega t)}{F(\Omega t)}
 \longrightarrow
 \left(\frac{2t}{\sinh(2t)}\right)^2
 \bigl((1-p)^2+p^2\bigr)<1.
\end{equation}
\end{theorem}

The proof of Theorem~\ref{thm:relative} is in
Appendix~\ref{app:population-proofs}. It joins the compact-intensity
coupling to Corollary~\ref{cor:finite-poisson-comparison}; it does not use a
local limit theorem.

%% file: sec_scope.tex
\section{Open questions}
A natural wider scaling is $q_\theta^\Omega(x,x+\nu)=\theta\Omega a_\nu(x/\Omega)$ near a concentrated stationary equilibrium \cite{Kurtz1970,AndersonCraciunKurtz2010}. A uniform Fisher-information approximation there is not proved here: for nonconstant total propensity one must couple both the endpoint and the compensated score, control its tails, and handle intensities beyond the local frozen approximation. Open problems include such an all-scales theorem, sharper quantitative intensity windows, relative coarse-scale bounds for general balanced marks, noisy or time-averaged observations, and the comparison with the binomial AR(1) literature mentioned in the introduction.

%% file: alias_cycle_details.tex
\section{Proof of the alias-depth expansion}\label{app:alias-details}
Take the finite nonzero mark model of Theorem~\ref{thm:alias}.
\begin{proof}
The joint mass of $(D,K)=(d,k)$ is $e^{-\lambda}b_{d,k}\lambda^k$.
For nonnegative weights $w_k$, their unnormalized conditional variance is
\begin{equation}\label{eq:pairwise}
 \sum_k k^2w_k-\frac{(\sum_k kw_k)^2}{\sum_k w_k}
 =\frac{\sum_{k<l}(k-l)^2w_kw_l}{\sum_k w_k}.
\end{equation}
First restrict the experiment to $K\le h$, without renormalizing its mass.
By the definition of $h$, every nontrivial fibre in this restriction has just
two lengths, $m_d<h$ and $h$. Its contribution to missing information is
\[
 e^{-\lambda}\frac{(h-m_d)^2b_{d,m_d}b_{d,h}
                         \lambda^{m_d+h}}
                         {b_{d,m_d}\lambda^{m_d}+b_{d,h}\lambda^h}
 =(h-m_d)^2b_{d,h}\lambda^h+O_p(\lambda^{h+1}).
\]
There are finitely many such fibres. Adding the omitted mass can only
increase the minimum squared prediction risk. Conversely, use the truncated
conditional mean, which lies in $[0,h]$, on supported fibres, and use zero
elsewhere. The additional risk is at most
\[
 \E[(K+h)^2\one_{\{K>h\}}]=O(\lambda^{h+1}).
\]
This proves the missing-information expansion and its remainder. Divide by
$\lambda$. Nonzero marks exclude an alias of lengths zero and one. If no
unequal lengths occur, $K$ is determined by $D$.
\end{proof}

%% file: fixed_generator_details.tex
\section{Fixed-generator details and other time scales}
\label{app:fixed-generator-details}
\subsection{Proof of the local classification}
Take the fixed finite irreducible row-generator experiment and notation
of Theorem~\ref{thm:classification}.
\begin{proof}
Let $\mathcal H$ be the ordered-state skeleton of Proposition~\ref{prop:holding}
and set $Z_t=\E[S_t\mid\mathcal H]$. The endpoint observation $Y=(X_0,X_t)$
is a function of $\mathcal H$, and the variance decomposition gives
\begin{equation}\label{eq:skeletonsplit}
 \mathcal M_Q(t)=\E\Var(S_t\mid\mathcal H)+\E\Var(Z_t\mid Y).
\end{equation}
For a fixed $k$-jump skeleton $i=i_0,\ldots,i_k=j$, integration over its
jump times gives mass
\[
 \pi_i\frac{t^k}{k!}\prod_{\ell=0}^{k-1}q_{i_\ell i_{\ell+1}}
 (1+O_Q(t)),
\]
and $Z_t=k+O_Q(t)$. Both expansions are uniform among skeletons with a
fixed bounded length. Indeed the holding factor lies between
$e^{-a_{\max}t}$ and $1$, and $0\le\int_0^t a(X_u)\,du\le a_{\max}t$.

Truncate at $K_t\le2$. The only different-length skeletons with the same
endpoints have lengths $0,2$ on a return or $1,2$ on a shortcut.
The pairwise variance formula gives the coefficient \eqref{eq:A2}.
Same-length one-jump skeletons with fixed endpoints are unique, and a
same-length two-jump discrepancy in $Z_t$ is $O_Q(t)$, contributing only
$O_Q(t^4)$. Poisson domination by $\Pois(a_{\max}t)$ bounds the squared
risk on omitted skeletons by $O_Q(t^3)$. The first term of
\eqref{eq:skeletonsplit} is $O_Q(t^3)$ by Proposition~\ref{prop:holding};
this proves \eqref{eq:Mtwo}.

If $A_2=0$, there is at most one supported length below three at each
endpoint pair. Truncate instead at $K_t\le3$. Every different-length pair
now contributing at order $t^3$ has lengths $m_{ij}<3$ and $3$.
Their masses sum to $\pi_i(B^3)_{ij}t^3/6$, and their score differences have
leading value $3-m_{ij}$. Thus the second term of
\eqref{eq:skeletonsplit} is $A_3t^3+O_Q(t^4)$. Same-length differences
contribute $O_Q(t^4)$ or less; the omitted squared risk is $O_Q(t^4)$.
Restoring the first term supplies $H t^3$ and proves \eqref{eq:Mthree}.
These risk bounds follow by using the retained conditional predictor on
supported fibres and zero on unsupported fibres; its absolute value is
bounded by $3+a_{\max}t$.

Positivity of all stationary masses gives $A_2>0$ exactly when $h=2$, and,
conditional on $A_2=0$, $A_3>0$ exactly when $h=3$. If rates are not
constant, some allowed edge joins two states of different escape rate;
otherwise irreducibility would make every $a_i$ equal. Hence $H>0$.
Divide the missing information by $\bar a t$ to obtain the asserted powers.
At constant escape the score is a centered Poisson count, so the previous
graph alias theorem applies without a holding-time term.
\end{proof}

%% file: population_comparison_proofs.tex
\section{Population-comparison proofs}\label{app:population-proofs}
\subsection{Bounds for the limiting compound-Poisson experiment}
The following is the proof of Lemma~\ref{lem:Fbounds}.
\begin{proof}
The strict upper inequality follows because $D=0$ leaves both $K=0$ and
$K=2$ possible. For the lower bound,
$\Cov(K,D^2)=\lambda$ and $\Var(D^2)=\lambda+2\lambda^2$; projection onto the
centered variable $D^2$ gives the result and strict positivity.

For completeness we prove the coarse upper bound. Conditional on $|D|=d$,
$K=d+2Z$ with weights proportional to
$(\lambda^2/4)^j/[j!(j+d)!]$. Put
$a(j)=\lambda^2/[4(j+d+1)]$. Index shifting gives
$\E[Zf(Z)]=\E[a(Z)f(Z+1)]$. Since $a$ is decreasing,
\[
 \Var Z=\Cov(a(Z),Z)+\E a(Z)\le\E Z.
\]
The same weights give $\E[Z(Z+d)]=\lambda^2/4$, so
$\E[K^2\mid |D|=d]=\lambda^2+d^2$. With
$\mu_d=\E[K\mid |D|=d]$, Jensen's inequality and
$\Var K\le2(\mu_d-d)$ imply
\[
 \sqrt{\lambda^2+(d+1)^2}-1\le\mu_d\le\sqrt{\lambda^2+d^2}.
\]
Thus $s(d)=\mu_d-\lambda$ satisfies $-1\le s(d)\le d^2/(2\lambda)$.
Using $\E D^4=\lambda+3\lambda^2$ gives
$\E s(D)^2\le7/4+1/(4\lambda)\le2$ for $\lambda\ge1$.

Finally, $|D|$ recovers $K$ whenever $K\le1$, whence
$1-F(\lambda)\le\lambda+1-e^{-\lambda}\le2\lambda$.
Continuity follows by truncating the complete score at a fixed $K$ cutoff:
on a compact intensity interval the Poisson second-moment tail is uniformly
small, while each truncated finite sum is continuous. The coarse bound
proves the remaining limit.
\end{proof}

\subsection{Uniform additive comparison}
We use the exact fixed-grid stationary experiment of
Proposition~\ref{prop:exact}. The two estimates below supply the proof of
Theorem~\ref{thm:uniform}.
\begin{lemma}[Clipped-score comparison]\label{lem:clip}
Suppose $K\sim\Pois(\lambda)$ and two observations $Y,Y_*$ are coupled using
the same $K$, with $\PP(Y\ne Y_*)\le\lambda\delta$. If
$J_Y=\E(\E[K-\lambda\mid Y])^2$, then for every $h>0$,
\begin{equation}\label{eq:clip}
 \frac{|J_Y-J_{Y_*}|}{\lambda}
 \le24h^2\delta+
 4\sqrt{\frac{\E[(|K-\lambda|-h)_+^2]}{\lambda}}.
\end{equation}
\end{lemma}
\begin{proof}
Write $S=K-\lambda$, let $C_h$ clip a real number to $[-h,h]$, and put
$S_h=C_h(S)-\E C_h(S)$. Then $|S_h|\le2h$ and $\Var S_h\le\Var S=\lambda$.
The last inequality follows by applying the Lipschitz property of $C_h$
to two independent copies of $S$. Also
$\|S-S_h\|_2^2\le\E[(|S|-h)_+^2]$.
For either observation, the contraction property of conditional expectation
gives
\[
 |\|\E[S\mid Y]\|_2^2-\|\E[S_h\mid Y]\|_2^2|
 \le2\sqrt\lambda\,\|S-S_h\|_2.
\]
For the clipped score use
\[
 \|\E[S_h\mid Y]\|_2^2
 =\sup_{|f|\le2h}\E[2S_h f(Y)-f(Y)^2].
\]
On the coupling event $Y=Y_*$ the objectives agree for each $f$; off it their
absolute difference is at most $24h^2$. Take the supremum and restore $S$
in both experiments.
\end{proof}

\begin{lemma}[Uniform Poisson score tail]\label{lem:poissontail}
For $0<\lambda\le L$, $x\ge1$, and
$h(L,x)=\sqrt{2eLx}+2x$,
\begin{equation}\label{eq:poissontail}
 \frac{\E[(K-\lambda)^2\one_{\{|K-\lambda|>h(L,x)\}}]}{\lambda}
 \le2e(1+2x)e^{-x}.
\end{equation}
\end{lemma}
\begin{proof}
For $S=K-\lambda$ an exponential tilt gives exactly
\[
 \frac{\E[S^2e^{uS}]}{\lambda}
 =[e^u+\lambda(e^u-1)^2]\exp\{\lambda(e^u-1-u)\}.
\]
For $|u|\le1$, the right side is at most
$(e+e^2Lu^2)\exp(eLu^2/2)$. Apply the exponential bound to the positive
and negative tails with $u=\min\{1,\sqrt{2x/(eL)}\}$. In either case
$eLu^2/2-u h(L,x)\le-x$ and $e+e^2Lu^2\le e(1+2x)$.
Summing the two tails proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Construct the actual embedded jump chain and a fair-sign walk with common
uniform random variables at each event, and the same independent
$K\sim\Pois(\lambda)$. Start the actual chain in $\pi_\Omega$.
At state $n$, the actual upward probability differs from $1/2$ by
$|n/\Omega-1/2|$. The embedded chain is stationary because its total escape
rate is constant. A union bound at the first disagreement therefore yields
\begin{equation}\label{eq:coupling}
 \PP(D_{\rm actual}\ne D_{\rm fair})
 \le\lambda\E_{\pi_\Omega}|N/\Omega-1/2|
 \le\frac{\lambda}{2\sqrt\Omega}.
\end{equation}
Include the same $N_0$ in both observations. It is independent of the fair
walk, so its inclusion does not alter $F$. Lemmas~\ref{lem:clip} and
\ref{lem:poissontail} imply
\begin{align}
 \sup_{0<\lambda\le L}|R_\Omega(\lambda)-F(\lambda)|
 &\le\mathcal E_\Omega(L,x),\label{eq:explicit}\\
 \mathcal E_\Omega(L,x)&=
 \frac{12h(L,x)^2}{\sqrt\Omega}
 +4\sqrt{2e(1+2x)e^{-x}}.\notag
\end{align}

To treat larger intensities, subdivide a bin into $m$ equal parts. Information
cannot decrease when these extra observations are retained. Stationarity and
orthogonality of the transition scores give
\begin{equation}\label{eq:refinement}
 R_\Omega(\lambda)\le R_\Omega(\lambda/m),\qquad m\in\NN,\ m\ge1.
\end{equation}
For $\lambda\ge L$, choose $m=\lfloor\lambda/L\rfloor$; then
$L\le\lambda/m\le2L$. Both $F(\lambda)$ and
$R_\Omega(\lambda)$ are bounded above by $2/L+\mathcal E_\Omega(2L,x)$, using
Lemma~\ref{lem:Fbounds}. Thus
\begin{equation}\label{eq:globalexplicit}
 \sup_{\lambda>0}|R_\Omega(\lambda)-F(\lambda)|
 \le\frac2L+\mathcal E_\Omega(2L,x).
\end{equation}
Take $x=\log(e\Omega)$ and $L=\Omega^{1/4}/\sqrt{x}$. The elementary inequality
$h(L,x)^2\le4eLx+8x^2$ proves \eqref{eq:uniform}; the additional
$x^2/\sqrt\Omega$ term is absorbed in its universal constant.
Finally, $1-\tau/T\le\Delta/T$ and $F(\lambda)\le2/\lambda$, so the
unobserved terminal remainder costs at most $2/(\Omega\theta T)$.
\end{proof}

\subsection{The relative window from finite residual control}
The following is the complete proof of Theorem~\ref{thm:relative}.
\begin{proof}
Write $n=\Omega$, $\ell=\log(en)$, $\rho=n^{-1/6}\ell^{1/3}$, and
$M=1/\rho=n^{1/6}\ell^{-1/3}$. For $n\ge16$, $M\ge1$: the
inequality $\sqrt n\ge\log(en)$ holds at 16 and its difference increases
for $n>4$. Also $M/n\le n^{-5/6}<1/4<t_0$.

The coupling behind \eqref{eq:explicit} uses the full observations
$Y=(N_0,D_{\rm actual})$ and $Y_*=(N_0,D_{\rm fair})$, using the same
initial count, Poisson event count and event uniforms. The first is
equivalent to $(N_0,N_\Delta)$; $N_0$ is independent of the fair walk,
so the information fraction of the second is $F$.
For $1\le\lambda\le M$, \eqref{eq:explicit} with $x=\ell$ and
Lemma~\ref{lem:Fbounds} give
\[
 \left|R_n/F-1\right|\le3M\,\mathcal E_n(M,\ell).
\]
Since $h(M,\ell)^2\le4eM\ell+8\ell^2$ and
$e^{-\ell}=(en)^{-1}$, the right side is at most
\begin{equation}\label{eq:relative-compact-explicit}
 \frac{144eM^2\ell}{\sqrt n}
 +\frac{288M\ell^2}{\sqrt n}
 +\frac{12\sqrt2M\sqrt{1+2\ell}}{\sqrt n}.
\end{equation}
The first term is $144e\rho$. Dividing the second by $\rho$ gives
$288\ell^{4/3}e^{-(\ell-1)/6}$, whose maximum for $\ell\ge1$ is
$4608e^{-7/6}$, attained at $\ell=8$. As $1+2\ell\le3\ell$,
the third term divided by $\rho$ is at most
$12\sqrt6\,n^{-1/6}\ell^{-1/6}\le12\sqrt6$. Hence
\begin{equation}\label{eq:relative-compact-rate}
 \sup_{1\le\lambda\le M}|R_n/F-1|
 \le(144e+4608e^{-7/6}+12\sqrt6)\rho<2000\rho.
\end{equation}
For the last inequality, $e<11/4$, $e^{7/6}>3$ by the cubic Taylor
lower bound, and $12\sqrt6<30$ bound the constant by $1962$.

For $M\le\lambda\le L$, Corollary~\ref{cor:finite-poisson-comparison}
instead gives
\[
 |R_n/F-1|\le9L/n+57/(8M)=9L/n+(57/8)\rho.
\]
Join the two intervals; if $L<M$, only the first is needed.
This proves \eqref{eq:relativewindow}. The corollary uses only the finite
residual certificate and the additive theorem, so this argument has no
dependence on the relative theorem itself.

For fixed $0<t\le t_0$, \eqref{eq:finite-gaussian-identity} gives
$ntB_n(t)\to g(t)$, and \eqref{eq:residual-uniform} gives
$nt\{R_n(nt)-B_n(t)\}\to0$. The one-sided compound-Poisson bounds in
\eqref{eq:finite-F-one-sided} imply $\lambda F(\lambda)\to1/2$.
Thus $R_n(nt)/F(nt)\to2g(t)$, which equals the expression in
\eqref{eq:relativeboundary}. Both $2t/\sinh(2t)$ and
$(1-p)^2+p^2$ are strictly below one for $t>0$.

If $L_n/n\to0$, \eqref{eq:relativewindow} applies eventually and its
right side vanishes. Conversely, if this ratio does not vanish, choose
$\delta>0$ and a subsequence with $L_n/n\ge\delta$; fix
$0<t<\min\{\delta,t_0\}$. Then $nt\in[1,L_n]$ eventually on that
subsequence, and \eqref{eq:relativeboundary} keeps the relative error
away from zero. This proves \eqref{eq:relativeiff}.
\end{proof}

%% file: finite_certificate_proofs.tex
\section{Finite information certificates}\label{app:finite-proofs}
\subsection{All-population endpoint bounds}
The following is the complete proof of Theorem~\ref{thm:finite-certificate}.
\begin{proof}
The complete log-clock score is $C=K-\lambda$, where
$K\sim\Pois(\lambda)$. For $Y=(N_0,N_\Delta)$, its conditional expectation
$S=\E[C\mid Y]$ is the endpoint log-clock score. Hence
\begin{equation}\label{eq:finite-score-risk}
 \E S^2=\lambda R_n(\lambda),\qquad
 \lambda(1-R_n(\lambda))=\inf_f\E[(K-f(Y))^2].
\end{equation}
The infimum is over square-integrable endpoint predictors.

\paragraph{Quadratic projection.}
Put $p=(1-e^{-2t})/2$, $u=n(1-p)$, $q=np$, and
\[
 A=N_0+N_\Delta-n,\qquad D=N_\Delta-N_0.
\]
In the independent stationary-particle representation, each particle
contributes $(\pm1,0)$ with probabilities $(1-p)/2$, or $(0,\pm1)$ with
probabilities $p/2$. The $n$ particle contributions are independent;
successive observation intervals are not. Their second and fourth moments
give
\[
 \E A^2=u,\quad \E D^2=q,\quad
 \E A^4=3u^2+u(-2+3p),\quad
 \E D^4=3q^2+q(1-3p),
\]
and $\E A^2D^2=n(n-1)p(1-p)$. For example, the last identity follows by
expanding the sums and using that a single particle cannot contribute to
both axes. Therefore the centered quadratics $W_1=A^2-u$ and $W_2=D^2-q$
have covariance matrix
\begin{equation}\label{eq:finite-quadratic-covariance}
 \Gamma=\begin{pmatrix}
  2u^2+u(-2+3p)&-np(1-p)\\
  -np(1-p)&2q^2+q(1-3p)
 \end{pmatrix}.
\end{equation}
Freeze the centering constants $u,q$ at the parameter value being
evaluated. The score identity differentiates the raw moments, at fixed
physical spacing $\Delta$, and gives
\begin{equation}\label{eq:finite-quadratic-score}
 v:=\begin{pmatrix}\E[SW_1]\\\E[SW_2]\end{pmatrix}
 =nt e^{-2t}\begin{pmatrix}-1\\1\end{pmatrix}.
\end{equation}
Here the log-clock derivative is $t\partial_t$, and $p'(t)=e^{-2t}$.
For $n\ge2$,
\[
 \det\Gamma=2n^2p(1-p)(n-1)
                  \{1+2(n-2)p(1-p)\}>0.
\]
The orthogonal projection of $S$ onto $\operatorname{span}\{W_1,W_2\}$
has squared norm $v^\top\Gamma^{-1}v$. Direct inversion gives
\begin{equation}\label{eq:finite-projection-bound}
 \frac{v^\top\Gamma^{-1}v}{nt}
 =H_0(t)\frac{(1-p)^2+p^2}{1+2(n-2)p(1-p)}=B_n(t).
\end{equation}
Thus $R_n(nt)\ge B_n(t)$. For $n=1$, this covariance matrix is singular;
the direct parity calculation \eqref{eq:omegaone} instead yields
$R_1(t)=H_0(t)=B_1(t)$.

\paragraph{Labelled endpoints.}
Revealing every particle's initial and final state refines the aggregate
observation. Each parity-flip indicator is Bernoulli with probability $p$,
and its log-clock information is $(tp'(t))^2/[p(1-p)]$. The labelled
experiment therefore has information $n(tp'(t))^2/[p(1-p)]$. Dividing by
$nt$ and applying data processing gives
\[
 R_n(nt)\le\frac{t e^{-4t}}{p(1-p)}=H_0(t).
\]
These indicators count particles with different endpoint states, not the
actual number of reactions $K$.

\paragraph{Prediction by the endpoint displacement.}
The predictor $f(Y)=|D|$ recovers $K$ when $K\le1$. At $K=2$ its squared
error is four exactly on a return to the initial aggregate count. The
embedded chain selects a uniformly random particle at each event. With
probability $1/n$ the same particle is selected twice; otherwise a return
requires opposite initial states, with probability $1/2$. Thus the
stationary two-step return probability is
\begin{equation}\label{eq:finite-return}
 \bar r_n=\frac1n+\frac12\left(1-\frac1n\right)=\frac{c_n}{2}.
\end{equation}
For $K\ge3$, $|D|\le K$ gives $(K-|D|)^2\le K^2$. Consequently
\[
 \lambda(1-R_n(\lambda))\le
 c_n\lambda^2e^{-\lambda}+\E[K^2\one_{\{K\ge3\}}].
\]
Since $\E K^2=\lambda+\lambda^2$, removal of the $K=1,2$ terms gives
\[
 \frac{\E[K^2\one_{\{K\ge3\}}]}{\lambda}
 =1+\lambda-(1+2\lambda)e^{-\lambda}.
\]
This proves the upper loss bound $1-R_n\le U_n$.

\paragraph{Retaining only zero jumps and two-jump returns.}
Deleting other histories decreases every squared prediction risk, and
therefore decreases its infimum in \eqref{eq:finite-score-risk}. Given
$N_0=i$, write $r_i=[2i(n-i)+n]/n^2$ for the embedded two-step return
probability. The retained diagonal weights are
\[
 w_0=e^{-\lambda},\qquad w_2=e^{-\lambda}\lambda^2r_i/2.
\]
The minimum unnormalized squared risk for these two masses is
\[
 \frac{4w_0w_2}{w_0+w_2}
 =\frac{2\lambda^2e^{-\lambda}r_i}{1+\lambda^2r_i/2}.
\]
Average over the stationary initial count. Since $0\le r_i\le1$ and
$\E r_i=\bar r_n=c_n/2$, bounding the denominator above by
$1+\lambda^2/2$ yields
\[
 \lambda(1-R_n(\lambda))\ge
             \frac{c_n\lambda^2e^{-\lambda}}{1+\lambda^2/2}.
\]
This proves the lower loss bound and completes \eqref{eq:finite-certificate}.
After cancellation of the common Poisson weight, the rational denominator
$1+\lambda^2r_i/2$ is at least one. No rare endpoint probability needs to be
bounded below in this argument.
\end{proof}

%% file: finite_residual_proof.tex
\subsection{The exact residual and its global norm}
Take the model and parameters of Theorem~\ref{thm:finite-residual}.
The following is its complete proof.
\begin{proof}
\par\smallskip\noindent\textbf{Exact conditional polynomials and parity.}
Let $M$ be the number of particles with different initial and terminal
states. Then $M\sim\Bin(n,p)$, and, conditional on $M$,
\[
 A=\sum_{j=1}^{n-M}\varepsilon_j,\qquad
 D=\sum_{j=1}^{M}\eta_j,
\]
where the two sets of signs are independent symmetric Rademacher variables.
The correlated-Bernoulli construction is classical
\cite[Theorem~1 and Section~6]{DiaconisGriffiths2012}.
This is an exact endpoint representation; $M$ is not the actual jump count
$K$. With $X=M-np$, differentiation at fixed physical grid gives
\begin{equation}\label{eq:residual-latent-score}
 S=\gamma\E[X\mid Y].
\end{equation}
Indeed the complete score for the endpoint representation in coordinate
$p$ is $X/w$, and the log-clock derivative is $tr\partial_p$.

Write $M=\sum_{i=1}^n B_i$ with independent Bernoulli indicators $B_i$.
The subset polynomials below normalize the classical binomial
Krawtchouk likelihood-derivative polynomials
\cite[Eq.~(3.2)]{TakeuchiTakemura1987}. We derive their norms and
conditional endpoint identities in the present notation.
For $1\le j\le n$, define
\[
 H_j=j!\sum_{|I|=j}\prod_{i\in I}(B_i-p),
\]
and set $H_j=0$ for $j>n$. Expanding gives
\begin{align}
 H_1&=X,& H_2&=X^2-rX-\nu,\notag\\
 H_3&=X^3-3rX^2+
       \{2r^2-(3n-2)w\}X+2nwr.
 \label{eq:residual-polynomials}
\end{align}
The last polynomial is zero on the binomial support when $n=2$, consistent
with the empty-subset definition. Independence and centering show
\begin{equation}\label{eq:residual-polynomial-norms}
 \E[H_jH_k]=0\ (j\ne k),\qquad
 \E H_j^2=j!(n)_j w^j.
\end{equation}
For distinct subsets some centered factor occurs once, so its expectation
is zero; identical subsets give $w^j$. These observations prove both
identities, where $(n)_j=n(n-1)\cdots(n-j+1)$ is the falling factorial,
with $(n)_j=0$ for $j>n$.

Set $\widehat H_j=\E[H_j\mid Y]$ and $L=s^2W_2-p^2W_1$.
For fixed admissible endpoints $(A,D)=(a,z)$, the conditional weights of
$M=m$ are proportional to
\[
 \frac{s^{n-m}p^m}
 {\left(\frac{n-m+a}{2}\right)!
  \left(\frac{n-m-a}{2}\right)!
  \left(\frac{m+z}{2}\right)!
  \left(\frac{m-z}{2}\right)!}.
\]
Only nonnegative factorial arguments are admitted: $|D|\le m\le n-|A|$.
Feasible values of $m$ have fixed parity and are spaced by two.
Their successive-weight identity is
\[
 s^2\{(m+2)^2-z^2\}\,\Pr(M=m+2\mid Y)
 =p^2\{(n-m)^2-a^2\}\,\Pr(M=m\mid Y).
\]
The omitted endpoint terms vanish at the feasible lower and upper bounds.
Summing along this parity class therefore gives
\[
 p^2\E[(n-M)^2-A^2\mid Y]
 =s^2\E[M^2-D^2\mid Y].
\]
Substitution of $M=np+X$ and \eqref{eq:residual-polynomials} yields
\begin{equation}\label{eq:residual-parity-identity}
 d\widehat H_1=L-r\widehat H_2.
\end{equation}
Now $\E[W_1\mid M]=-X$ and $\E[W_2\mid M]=X$.
Since $H_2$ is orthogonal to $X$,
$\E[\widehat H_2W_1]=\E[\widehat H_2W_2]=0$.
Thus \eqref{eq:residual-parity-identity} is an orthogonal decomposition:
\begin{equation}\label{eq:residual-orthogonal-decomposition}
 \begin{aligned}
  \Pi_2S&=\frac{\gamma L}{d},\qquad
      S-\Pi_2S=-\frac{\gamma r}{d}\widehat H_2,\\
  E_n(t)&=\frac{\gamma^2r^2}{d^2}\E\widehat H_2^2.
 \end{aligned}
\end{equation}

\par\smallskip\noindent\textbf{A differentiated likelihood certificate.}
Let $f_y(p)$ denote the positive joint mass of an admissible endpoint pair.
Its finite Bernoulli mixture, whose conditional signs have no $p$
dependence, gives
\[
 \widehat H_j=w^j\frac{f_y^{(j)}}{f_y},\qquad j=1,2,3.
\]
To see this directly, differentiate the product of $n$ linear Bernoulli
probabilities. The $j$th derivative sums ordered choices of $j$ distinct
factors and hence gives precisely the subset polynomial $H_j/w^j$.
For $n=2$, both the third derivative and $H_3$ are zero.
Equation~\eqref{eq:residual-parity-identity} becomes
\[
 rw^2f_y''+dwf_y'-Lf_y=0.
\]
Differentiate this identity at fixed endpoint pair, and put
$\beta=(dw)'=r\{1+4(n-2)w\}$. Since
$dw+(rw^2)'=we$, the result is
\begin{equation}\label{eq:residual-differentiated-identity}
 \begin{aligned}
  e\widehat H_2&=(L-\beta)\widehat H_1+wL'-r\widehat H_3,\\
  L'&=-2sD^2-2pA^2-n(r^2-2w).
 \end{aligned}
\end{equation}
The projection statistics in the previous paragraph are evaluated at the
given parameter with their centers held fixed. Here $L(p)$ is a moving
coefficient of an identity valid throughout the parameter family; its
derivative, including that of its centers, must be kept.

Define the latent polynomial $Z=(L-\beta)X+wL'-rH_3$. Then
\eqref{eq:residual-differentiated-identity} says
$\E[Z\mid Y]=e\widehat H_2$. Conditional Jensen gives the global estimate
\begin{equation}\label{eq:residual-jensen}
 \E\widehat H_2^2\le\frac{\E Z^2}{e^2}.
\end{equation}

\par\smallskip\noindent\textbf{Exact second moment.}
Conditional on $M$, $\E[L\mid M]=hX$ and
$\E[L'\mid M]=-nh-2rX$. Consequently
\[
 \E[Z\mid M]=hH_2-4(n-1)wrX-rH_3.
\]
Its three terms are orthogonal by \eqref{eq:residual-polynomial-norms}.
For a sum of $k$ independent Rademacher signs, the variance of its square
is $2k(k-1)$. The coefficients of $D^2$ and $A^2$ in $Z$ are respectively
$s^2(X-2p)$ and $-p^2(X+2s)$. Conditional independence therefore gives
\begin{align*}
 \Var(Z\mid M)&=2s^4(X-2p)^2M(M-1)\\
 &\quad+2p^4(X+2s)^2(n-M)(n-M-1).
\end{align*}
The binomial factorial weighting identity
$\E[(M)_2 g(M)]=(n)_2p^2\E[g(M'+2)]$, with
$M'\sim\Bin(n-2,p)$, yields
\[
 \E[M(M-1)(X-2p)^2]
 =n(n-1)p^2\{(n-2)w+4r^2\}.
\]
Selecting two zero indicators gives the horizontal counterpart with $s^2$
in place of $p^2$. Thus
\[
 \E\Var(Z\mid M)=2n(n-1)w^2h\{(n-2)w+4r^2\}.
\]
The squared norm of the conditional mean is
\[
 \E\bigl(\E[Z\mid M]\bigr)^2
 =2n(n-1)w^2\{h^2+(11n-14)wr^2\}.
\]
Variance decomposition proves $\E Z^2=\mathcal V_n(p)$, including $n=2$.
Together with \eqref{eq:residual-orthogonal-decomposition} and
\eqref{eq:residual-jensen}, this proves $E_n(t)\le T_n(t)$.
This calculation includes every endpoint cell. It requires neither a
Gaussian approximation nor a lower bound on a rare endpoint probability.

\par\smallskip\noindent\textbf{Uniform constants and relative width.}
On $0<t\le a_0$, $p\le1/4$, $w\le3/16$, $h\ge5/8$, and
$0<\gamma\le1$. Also $d\ge2\nu$ and
$e\ge2\nu+3/8>2\nu$. For $n\ge2$, all terms in the bracket defining
$\mathcal V_n$ are nonnegative and their sum is at most $5+12\nu$.
Hence
\[
 \mathcal V_n\le2\nu^2(5+12\nu),\qquad
 T_n(t)\le\gamma^2r^2
             \left(\frac3{2\nu}+\frac5{8\nu^2}\right).
\]
Using $\nu=\lambda r/\gamma$ gives
\[
 T_n(t)\le\frac{3\gamma^3r}{2\lambda}
              +\frac{5\gamma^4}{8\lambda^2}
 \le\frac3{2\lambda}+\frac5{8\lambda^2}.
\]
For the relative interval, the quadratic information formula is
$\lambda B_n(t)=\gamma^2\nu h/d$. Thus
\[
 \frac{T_n(t)}{\lambda B_n(t)}
 \le\frac{r^2}{h}\left(\frac3\nu+\frac5{4\nu^2}\right)
 =\frac{3\gamma r}{h\lambda}
             +\frac{5\gamma^2}{4h\lambda^2}
 \le\frac3\lambda+\frac2{\lambda^2},
\]
where $r\le h$, $h\ge5/8$, and $\gamma\le1$. Equation~\eqref{eq:residual-E}
proves both information bounds; the simplifications with constant $17/8$
use $\lambda\ge1$.
\end{proof}

\subsection{A finite comparison with the compound-Poisson experiment}
\begin{corollary}[A finite compound-Poisson comparison]
\label{cor:finite-poisson-comparison}
For $n\ge2$, $\lambda\ge1$, and $t=\lambda/n\le a_0$,
\begin{equation}\label{eq:finite-half-information}
 \left|\lambda R_n(\lambda)-\frac12\right|
 \le3t+\frac{17}{8\lambda}.
\end{equation}
For every $\lambda\ge1$,
\begin{equation}\label{eq:finite-F-half}
 \left|\lambda F(\lambda)-\frac12\right|
 \le\frac{17}{8\lambda}.
\end{equation}
Consequently, on the preceding $n,t,\lambda$ domain,
\begin{equation}\label{eq:finite-poisson-relative}
 \left|\frac{R_n(\lambda)}{F(\lambda)}-1\right|
 \le\frac{9\lambda}{n}+\frac{57}{8\lambda}.
\end{equation}
In particular, this relative error is at most $1/10$ throughout the
nonempty continuous region
\begin{equation}\label{eq:finite-poisson-ten-percent}
 n\ge25650,\qquad285/2\le\lambda\le n/180.
\end{equation}
\end{corollary}

The following is the proof of Corollary~\ref{cor:finite-poisson-comparison}.
\begin{proof}
Let $x=n(e^{4t}-1)$ and $a=x/(x+2)$. Then
\eqref{eq:finite-gaussian-identity} gives $\lambda B_n(t)=g(t)a$,
where $g(t)=\gamma^2h/2$. Since
$\gamma=4tr/(1-r^2)\ge r$ by $1-e^{-4t}\le4t$, and
$h=(1+r^2)/2$,
\[
 0\le\frac12-g(t)
 \le\frac{(1-\gamma^2)+(1-h)}2\le3t.
\]
Also $x\ge4\lambda$ and $g(t)\le1/2$, so
\[
 0\le\frac12-\lambda B_n(t)
 \le3t+\frac1{2(2\lambda+1)}
 \le3t+\frac1{4\lambda}.
\]
Use the sign and bound
$0\le E_n(t)=\lambda(R_n-B_n)\le17/(8\lambda)$ to obtain
\begin{equation}\label{eq:finite-half-one-sided}
 \frac12-3t-\frac1{4\lambda}
 \le\lambda B_n(t)\le\lambda R_n(\lambda)
 \le\frac12+\frac{17}{8\lambda}.
\end{equation}
This proves \eqref{eq:finite-half-information}.

For each fixed $\lambda\ge1$, let $n\to\infty$ with $t=\lambda/n$;
the preceding domain is then satisfied eventually.
The already proved uniform additive convergence in
Theorem~\ref{thm:uniform} gives $R_n(\lambda)\to F(\lambda)$.
Passing to this limit in \eqref{eq:finite-half-one-sided} gives
\begin{equation}\label{eq:finite-F-one-sided}
 \frac12-\frac1{4\lambda}\le\lambda F(\lambda)
 \le\frac12+\frac{17}{8\lambda},
\end{equation}
which also proves \eqref{eq:finite-F-half}. This is a limit of the information fractions
already defined with fixed physical designs, not a derivative of a
parameter-dependent grid.

Subtracting opposite endpoints of \eqref{eq:finite-half-one-sided} and
\eqref{eq:finite-F-one-sided} in both directions gives
\[
 |\lambda\{R_n(\lambda)-F(\lambda)\}|\le3t+\frac{19}{8\lambda}.
\]
For $\lambda\ge1$, Lemma~\ref{lem:Fbounds} gives
$\lambda F(\lambda)\ge\lambda/(1+2\lambda)\ge1/3$; division proves
\eqref{eq:finite-poisson-relative}. In
\eqref{eq:finite-poisson-ten-percent}, $t\le1/180<a_0$ and
\[
 9t+\frac{57}{8\lambda}
 \le\frac9{180}+\frac{57}{8\cdot(285/2)}=\frac1{10}.
\]
The condition $n\ge25650=180\cdot(285/2)$ makes the interval nonempty.
\end{proof}

%% file: finite_gaussian_proof.tex
\subsection{Posterior controls for the finite Gaussian envelope}
\label{app:finite-gaussian}
The following is the complete proof of Theorem~\ref{thm:finite-gaussian}.
Take $s,r,w,h,\nu,d,\gamma$ from \eqref{eq:residual-parameters}.
First suppose $n\ge2$ and $t>0$ is finite, so $0<p<1/2$,
$0<w<1/4$, and $r>0$.
Let $M\sim\Bin(n,p)$ be the parity-change particle count, and put
$X=M-np$ and $H_2=X^2-rX-\nu$. This $M$ is not the actual reaction
count $K$. Write $\widehat H_2=\E[H_2\mid A,D]$.
\begin{proof}
\par\smallskip\noindent\textbf{A posterior recurrence with no boundary remainder.}\quad
At an admissible endpoint $(A,D)=(a,z)$, the posterior weights $q_m$ are
proportional to
\[
 \frac{p^m s^{n-m}}
 {\left(\frac{n-m+a}{2}\right)!
  \left(\frac{n-m-a}{2}\right)!
  \left(\frac{m+z}{2}\right)!
  \left(\frac{m-z}{2}\right)!}.
\]
The complete feasible parity class has $m\ge|z|$ and $n-m\ge|a|$.
Its consecutive terms obey
\[
 p^2\{(n-m)^2-a^2\}q_m
 =s^2\{(m+2)^2-z^2\}q_{m+2}.
\]
Define the random polynomials
\[
 \alpha=p^2\{(n-M)^2-A^2\},\qquad
 \beta=s^2(M^2-D^2).
\]
At the highest posterior support point $\alpha=0$, and at the lowest
point $\beta=0$. Summing the recurrence gives, for every polynomial $f$,
\begin{equation}\label{eq:gaussian-control-identity}
 \E[\alpha f(M+2)\mid A,D]=\E[\beta f(M)\mid A,D].
\end{equation}
This includes singleton supports. Hence
\[
 T_f=(\alpha-\beta)f(M)+\alpha\{f(M+2)-f(M)\}
\]
has conditional mean zero. Use the three polynomials
\begin{equation}\label{eq:gaussian-controls}
 f_0=1,\qquad f_1=X-1,\qquad f_2=H_2-2X+2+r,
 \qquad T=(T_{f_0},T_{f_1},T_{f_2})^\top.
\end{equation}
Their coefficients are evaluated at the fixed parameter of interest.

\par\smallskip\noindent\textbf{The exact Gram calculation.}\quad
Put $\kappa=\E H_2^2=2n(n-1)w^2$, and define
$G=\E[TT^\top]/\kappa$ and $v=\E[H_2T]/\kappa$. Direct expansion gives
\begin{align}
 v_0&=-r,\qquad v_1=-2nw+8w-1,
 &v_2&=-r(4nw-10w+1),\label{eq:gaussian-cross-vector}\\
 G_{00}&=2(nw-4w+1),
 &G_{01}&=2r(2nw-6w+1),\notag\\
 G_{02}&=-2(10nw^2-3nw-24w^2+10w-1),\notag\\
 G_{11}&=2(2n^2w^2-27nw^2+5nw+54w^2-16w+1),\notag\\
 G_{12}&=2r(7n^2w^2-57nw^2+8nw+90w^2-20w+1),\notag\\
 G_{22}&=2(6n^3w^3-154n^2w^3+27n^2w^2+772nw^3\notag\\
 &\hspace{27mm}-215nw^2+13nw-984w^3+334w^2-32w+1).
 \label{eq:gaussian-gram}
\end{align}
The matrix is symmetric. For completeness, all entries follow by
substituting the controls in \eqref{eq:gaussian-controls}, conditioning
first on $M$, and using
\begin{align*}
 \E[A^2\mid M]&=n-M,&\E[A^4\mid M]&=3(n-M)^2-2(n-M),\\
 \E[D^2\mid M]&=M,&\E[D^4\mid M]&=3M^2-2M,\\
 \E[A^2D^2\mid M]&=(n-M)M.
\end{align*}
The signs on the two axes are conditionally independent. The remaining
binomial moments, through degree eight, are obtained from
\[
 \E M^j=\sum_{\ell=0}^j
       \left\{\begin{matrix}j\\\ell\end{matrix}\right\}(n)_\ell p^\ell.
\]
This identity expands powers in the falling-factorial basis and counts
ordered distinct Bernoulli coordinates. As one entry check,
$T_{f_0}=L-dX-rH_2$ with the $L$ of the residual proof. Orthogonality
gives $\E[H_2T_{f_0}]=-r\kappa$, and the conditional fourth moments give
$\E T_{f_0}^2=2\kappa(nw+r^2)$, the displayed $v_0,G_{00}$.

\par\smallskip\noindent\textbf{A positive rational majorant for $n\ge4$.}\quad
Define
\begin{align}
 Q(n,w)&=12n^3w^3-142n^2w^3+23n^2w^2
       +624nw^3-240nw^2+24nw\notag\\
 &\hspace{12mm}-1152w^3+784w^2-180w+14,
 \label{eq:gaussian-Q}\\
 P(n,w)&=-3w^2hn^2+w(76w^2-28w+4)n
       +576w^3-536w^2+152w-14.
 \label{eq:gaussian-P}
\end{align}
Expansion of the determinant gives
\[
 \det G=8w^3(n-3)(n-2)^2 Q(n,w).
\]
For $k=n-4\ge0$ and $v_*=1/4-w\ge0$,
\begin{align*}
 Q(n,w)&=12w^3k^3+(2w^3+23w^2)k^2
    +w(64v_*^2+24v_*+14)k\\
 &\quad+160v_*^3+72v_*^2+18v_*+5/2>0.
\end{align*}
Since $G$ is a Gram matrix, it is positive semidefinite; its nonzero
determinant makes it positive definite. Its inverse is therefore valid.
For every deterministic vector $c$, conditional Jensen and
$\E[T\mid A,D]=0$ give
\[
 \E\widehat H_2^2\le\E(H_2-c^\top T)^2.
\]
Minimize the right side at $c=G^{-1}v$. Substitution of
\eqref{eq:gaussian-cross-vector}--\eqref{eq:gaussian-gram}, or the
adjugate identity, gives
\begin{equation}\label{eq:gaussian-norm-certificate}
 \E\widehat H_2^2\le
 C_n(p):=\kappa(1-v^\top G^{-1}v)
 =\frac{n(n-1)w^2d\{3nwh+200w^2-110w+14\}}{Q(n,w)}.
\end{equation}
The exact gap is
\begin{equation}\label{eq:gaussian-norm-gap}
 \frac{hd}{2}-C_n(p)=-\frac{d^2P(n,w)}{2Q(n,w)}.
\end{equation}
As a quadratic in $n$, $P$ has strictly negative leading coefficient
$-3w^2h$ and discriminant $-8w^2Z(w)$, where
\[
 Z(w)=1006w^4-1940w^3+1086w^2-242w+19.
\]
On $0<w\le3/16$, put $u=3/16-w\ge0$. Then
\[
 Z(3/16-u)=1006u^4+\frac{2371}{2}u^3+
 \frac{13245}{64}u^2+\frac{6571}{512}u+\frac{8519}{32768}>0.
\]
For $0<w\le3/16$, this proves $P(n,w)<0$ for every real $n$.
For $3/16\le w<1/4$, put $v_*=1/4-w\in(0,1/16]$.
The quadratic $P$ is strictly concave in $n$, and direct substitution gives
\[
 \partial_nP(4,w)=w(124v_*^2-10v_*-5/4),\qquad
 P(4,w)=-976v_*^3+36v_*^2-3v_*-1/4.
\]
Since $124v_*^2\le(31/4)v_*$ and $36v_*^2\le(9/4)v_*$,
\[
 \partial_nP(4,w)\le w\{-9v_*/4-5/4\}<0,\qquad
 P(4,w)\le-976v_*^3-3v_*/4-1/4<0.
\]
Concavity makes the derivative decrease for $n\ge4$, so $P(n,w)<0$
throughout the remaining parameter interval as well. All denominators in
\eqref{eq:gaussian-norm-gap} are positive, proving
$\E\widehat H_2^2<hd/2$ for $n\ge4$.

\par\smallskip\noindent\textbf{The singular populations $n=2,3$.}\quad
No Gram inverse is used for these populations. The full joint weights are
\[
 b_m(a,z)=\frac{n!2^{-n}p^m s^{n-m}}
 {\left(\frac{n-m+a}{2}\right)!
  \left(\frac{n-m-a}{2}\right)!
  \left(\frac{m+z}{2}\right)!
  \left(\frac{m-z}{2}\right)!},
\]
with only nonnegative integer factorial arguments admitted. Evaluating
the finite sum
\[
 \E\widehat H_2^2=
 \sum_{a,z}\frac{\{\sum_m b_m(a,z)H_2(m)\}^2}{\sum_m b_m(a,z)}
\]
over every feasible cell gives
\begin{align*}
 n=2:\quad&\E\widehat H_2^2=2w^2/h,
 &\frac{hd}{2}-\E\widehat H_2^2&=\frac{r^2}{2h}>0,\\
 n=3:\quad&\E\widehat H_2^2=
 \frac{6w^2(1+2w)(2-7w)}{2-8w+9w^2},\\
 &\frac{hd}{2}-\E\widehat H_2^2=
 \frac{(1+2w)^2(33w^2-16w+2)}{2(2-8w+9w^2)}>0.
\end{align*}
At $n=2$, $d=1$. At $n=3$, the denominator is decreasing on
$[0,1/4]$ and has minimum $9/16>0$. The numerator quadratic has
positive leading coefficient and discriminant $-8$, proving its sign.

\par\smallskip\noindent\textbf{Translation to clock information.}\quad
The conditional-score and parity identities in the proof of
\eqref{eq:residual-orthogonal-decomposition} are exact for $0<p<1/2$;
their algebra does not use the small-time restriction on the residual
remainder certificate. In this full parameter range,
$d=1+2(n-2)w$ and the quadratic covariance matrix satisfies
\[
 \det\Gamma=2n^2w(n-1)d>0,\qquad n\ge2.
\]
Thus its projection is well-defined, with exact squared norm
$\lambda B_n(t)=\gamma^2\nu h/d$. The parity identity
$d\widehat H_1=L-r\widehat H_2$ and orthogonality of
$\widehat H_2$ to $W_1,W_2$ then give
\[
 \lambda R_n(\lambda)=\gamma^2
 \left\{\frac{\nu h}{d}+\frac{r^2}{d^2}\E\widehat H_2^2\right\}
 <\gamma^2\left\{\frac{\nu h}{d}+\frac{r^2h}{2d}\right\}
 =\frac{\gamma^2h}{2}=g(t).
\]
This is the exact endpoint experiment, without a Gaussian approximation
or a removed set of rare cells. For $n\ge4$, the more precise certificate
\eqref{eq:gaussian-norm-certificate} and its gap yield
\[
 \lambda R_n(\lambda)
 \le g(t)+\frac{\gamma^2r^2P(n,w)}{2Q(n,w)}<g(t).
\]
For $n=1$, the exact parity score is $S=\gamma(M-p)$, with
$M\sim\operatorname{Bernoulli}(p)$. Thus
$\lambda R_1=\gamma^2w$ and
$g(t)-\lambda R_1=\gamma^2r^2/2>0$ for finite $t>0$.
This uses no Gram inverse and keeps $R_1=B_1$.
Finally, put $x=n(e^{4t}-1)\ge4\lambda$. The exact quadratic formula
\eqref{eq:finite-gaussian-identity} gives
$\lambda B_n(t)=g(t)x/(x+2)$, hence
$1\le R_n/B_n<1+2/x\le1+1/(2\lambda)$. The ten-percent claim follows
when $\lambda\ge5$.
At every fixed $t>0$, $x=n(e^{4t}-1)\to\infty$.
The bounds $g(t)x/(x+2)\le ntR_n(nt)<g(t)$ therefore prove
\eqref{eq:finite-gaussian-limit} by squeezing, without a differentiated
local limit theorem.
\end{proof}